\ifdefined\pdftrailerid\pdftrailerid{}\pdfinfoomitdate=1\fi
\documentclass[11pt,a4paper]{amsart}
\usepackage{xcolor}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}

\definecolor{JournalInk}{RGB}{24,58,96}
\hypersetup{colorlinks=true,linkcolor=JournalInk,citecolor=JournalInk,urlcolor=JournalInk,
 pdfauthor={Eren Ercan},pdftitle={A sharp bound of six for transversal gates on invariant quantum codes},bookmarksnumbered=true,bookmarksdepth=2}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{researchquestion}{Question}
\title[Transversal gates on invariant codes]{A sharp bound of six for transversal gates on invariant quantum codes}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}

\begin{abstract}
We prove a sharp bound of six projectively distinct reversible
transversal gates for invariant quantum codes whose full local
pointwise stabilizer is one collective simple Lie algebra, even
with arbitrary entangled invariant resources, when every accepted
output block returns to the invariant sector before any discard.
For $t$ unknown
blocks the exact group is $\Gamma\wr S_t$, where $\Gamma$ is the
projective logical image of the representation-preserving outer
automorphisms.  The bound six is attained by triality on four
copies of the adjoint representation of $\mathrm{Spin}(8)$.
The stabilizer hypothesis holds on four physical sites for every
self-dual irreducible representation of every compact connected
simple group.  In particular, four spin-$(d-1)/2$ systems encode
a logical $d$-level system for every $d\ge2$, and their only
resource-assisted one-output channels are
$X\mapsto aX+\operatorname{Tr}(X)\sigma$.
A traceless logical unitary has optimal normalized diamond error
exactly $1-d^{-2}$, independently of resource size and entanglement.
Exact return of individual resource marginals forces the identity
channel.  More generally, every accepted product branch sends
each unknown data block to a distinct output, applies a collective
normalizer action, and acts separately on the resource; all
separable operations are nonnegative sums of these branches.
We also determine the exact group $(S_m)^q$ and separable operation
cone on every tensor power of every fundamental
$\mathrm{SU}(n)$ singlet subspace, with $q$ its number of
nontrivial physical tensor factors.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}

An invariant quantum code stores information in vectors fixed by
a collective symmetry.  Let $G$ be a compact connected group
with simple Lie algebra $\mathfrak g$, let $V$ be a nontrivial
irreducible unitary representation, and put
\[
 C=(V^{\otimes r})^G.
\]
For $m$ encoded blocks, group the corresponding physical positions
into $r$ parties.  Each party may act on all of its $m$ systems
together.  We allow arbitrary entanglement between the resource
blocks, separable completely positive maps, postselection and
classical records.  The resource is initially independent of the
unknown data and may be mixed.  The complete accepted output must return to
$C^{\otimes m}$ before any blocks are discarded.  Intermediate
states of an LOCC protocol may leave the invariant sectors.

The relevant hypothesis identifies the full pointwise local
stabilizer of the data code:
\begin{equation}
 \left\{(X_i)\in\mathfrak{su}(V)^r:
       \left(\sum_iX_i^{(i)}\right)C=0\right\}
     =\{(X,\ldots,X):X\in\mathfrak g\}.
 \label{eq:intro-full-stabilizer}
\end{equation}
It uses every traceless local operator, including those outside
the represented Lie algebra.  The first main theorem turns this
local condition into a complete global restriction, with a
constant independent of all Hilbert-space dimensions.

\begin{maintheorem}[A sharp bound of six]\label{entry1}\label{orig134-1}
\label{main:six-gates}
Suppose $r\ge3$, $\dim C\ge2$, and
\eqref{eq:intro-full-stabilizer} holds.
Let $\Gamma$ be the projective logical image on $C$ of
\[
 N_{\mathrm U(V)}(G)/(\mathrm U(1)G).
\]
Allow arbitrary finite entangled resources in powers of $C$ and
separable accepted operations, with every output block returned
to $C$ before any blocks are discarded.  The exact projective group of reversible logical operations on
one unknown block is $\Gamma$, and
\[
 |\Gamma|\le|\operatorname{Out}(\mathfrak g)|\le6.
\]
The exact group on $t$ unknown blocks is
$\Gamma\wr S_t=\Gamma^t\rtimes S_t$.
All of these gates have product-unitary implementations without
resources.  The bound six is attained for
$G=\mathrm{Spin}(8)$, its $28$-dimensional adjoint representation,
and $r=4$.

For one unknown block, every conditional channel obtained by
keeping one output has the form
\[
 \mathcal N(X)=\sum_{\gamma\in\Gamma}
     a_\gamma U_\gamma XU_\gamma^*
         +\operatorname{Tr}(X)\sigma,
 \quad a_\gamma\ge0,\quad\sigma\succeq0,\quad
 \sum_\gamma a_\gamma+\operatorname{Tr}\sigma=1.
\]
Every channel of this form is attained by a choice of resource.
Acceptance probabilities are independent of the input, including
inputs entangled with an external reference.
\end{maintheorem}

The discrete freedom comes from diagram automorphisms of the
simple Lie algebra.  Its exact projective image on the invariant
space is part of the theorem; it may be smaller than the outer
automorphism group.  The proof of necessity treats the full
resource stabilizer, which can contain additional symmetries
coupling its blocks.  No decomposition of the resource state or
its stabilizer is assumed.

The local stabilizer condition has an explicit realization on
four physical sites throughout the self-dual representation
families.  The resulting spin codes give a particularly direct
channel classification and a sharp approximation bound.

\begin{maintheorem}[Four-site codes in every logical dimension]\label{entry2}\label{orig134-2}
\label{main:four-site-spin-codes}
For every self-dual nontrivial irreducible unitary representation
$V$ of a compact connected group with simple Lie algebra, the
four-site invariant code $(V^{\otimes4})^G$ has dimension at least two
and satisfies
\eqref{eq:intro-full-stabilizer}.
For each integer $d\ge2$, the spin-$(d-1)/2$ representation
$V_{(d-1)/2}$ of $\mathrm{SU}(2)$ gives a code
\[
 C_d=(V_{(d-1)/2}^{\otimes4})^{\mathrm{SU}(2)},
 \qquad\dim C_d=d.
\]
Thus four physical $d$-level systems encode one logical
$d$-level system.  With arbitrary finite entangled resources in
powers of $C_d$, every conditional channel on the designated
data output is exactly of the form
\[
 \mathcal N(X)=aX+\operatorname{Tr}(X)\sigma,
 \qquad 0\le a\le1,\quad\sigma\succeq0,\quad
 \operatorname{Tr}\sigma=1-a,
\]
and every such channel is attainable by choosing the resource.
The following conclusions hold under the same exact final
invariant-sector return.
\begin{enumerate}
\item Exact return of every individual resource marginal, for
      every data input, forces the identity channel on data and
      any reference.  The initial resource may be entangled and mixed.
\item If resource marginal $j$ returns within trace distance
      $\varepsilon_j$ uniformly over all data inputs, then
      \[
       \tfrac12\|\mathcal N-\operatorname{id}_{C_d}\|_\diamond
          \le\min\{1,\,2\textstyle\sum_j\varepsilon_j\}.
      \]
\item For every traceless unitary $U$ on $C_d$,
      \[
       \inf_{\mathcal N}\tfrac12
          \|\mathcal N-\operatorname{Ad}_U\|_\diamond
              =1-d^{-2}.
      \]
      A maximally mixed logical resource and a whole-block swap
      attain the infimum.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:general-resource-routing} gives the full operator
statement behind these consequences.  For any number of unknown
codes with the stated complete stabilizer, every nonzero product
branch has the restriction
\[
 c\Pi_\iota
   \left(\bigotimes_a T_{v_a}|_{C_a}\otimes W|_R\right),
\]
where $\iota$ sends different data blocks to different outputs,
$T_{v_a}$ is a collective normalizer action, and $W$ acts only
on the resource.  This factorization holds on the entire data
tensor product and with every reference system.  On the spin
codes each collective normalizer acts as a scalar, so every
unknown block is transmitted unchanged.

Two elementary structural arguments establish the factorization.
First, operators which have the same action at every physical
position of an invariant resource form a finite-dimensional
commutative $*$-algebra.  Transfer through a third position
proves commutativity.  Connected collective symmetry fixes each
minimal projection, and irreducibility therefore makes the algebra
scalar.  This removes every mixed data--resource stabilizer
without imposing a multiplicity condition on local operator
representations.  Second, a highest-weight argument forces each
data simple ideal to occupy exactly one output factor.
The four-site realization uses three invariant pair products to
identify a common local generator, then an invariant Casimir
tensor to recover the represented Lie algebra itself.

The paper also gives an exact classification for all subspaces
of the fundamental $\mathrm{SU}(n)$ singlet sector, including
those with several stabilizer components.
If $C=\bigotimes_BC_B$ is its finest physical tensor factorization
and $q$ counts the factors of dimension at least two, the exact
projective logical group on $C^{\otimes m}$ is $(S_m)^q$.
Every nonzero product filter is a scalar multiple of one of
these permutations, and the complete separable operation cone
is their nonnegative span under conjugation
(Theorem~\ref{thm:multicopy-singlet-operations}).
Theorem~\ref{thm:arbitrary-singlet-resource-routing} gives the
explicit covariance proof for arbitrary entangled resources in
the fundamental representation, while
Theorem~\ref{thm:heterogeneous-singlet-return} treats different
input codes whose stabilizer parts have at least three sites.

The Eastin--Knill theorem proves that local-error-detecting
codes cannot have a universal transversal gate set
\cite{c134-EastinKnill}.  Here the relevant gate groups and complete
resource-assisted channel classes are determined explicitly,
and the constant six is attained.
Lyons and Walck developed the one-copy qubit singlet stabilizer
structure \cite{c134-LyonsWalck}.  We give the covariance partition and polar filter arguments below.  The Lie-theoretic ingredients concerning highest weights,
inner derivations and diagram automorphisms are classical
\cite{c134-Samelson}.

The fixed physical partition and final support condition have
operational consequences.  Exchange interactions between
positions within a block can support universal computation on
decoherence-free subspaces \cite{c134-BaconKempeLidarWhaley}.
Entangled resources can assist nonlocal Hamiltonian simulation
when nonlocal interactions are supplied \cite{c134-VidalCirac}.
Encoded gate teleportation consumes measured blocks
\cite{c134-GottesmanChuang}; Section~\ref{sec:consuming-blocks}
gives its exact amplitude and probability.
The quantitative statements above require exact return to the
invariant sectors.  Approximate return of the resource marginals
keeps that sector condition.

\section{Invariant codes for every compact simple group}
\label{sec:general-simple-group-resources}

Let $G$ be a compact connected group with simple Lie algebra
$\mathfrak g$, and let $\rho:G\to\mathrm U(V)$ be a nontrivial
irreducible unitary representation, with $d=\dim V$.
Write
\[
 S_G=(V^{\otimes r})^G,\qquad r\ge3.
\]
We identify $\mathfrak g$ with its injective image in
$\mathfrak{su}(V)$ and $G$ with its image when writing a normalizer.
For a nonzero code $C\subseteq S_G$, its full traceless local
pointwise stabilizer is
\[
 \mathfrak h_C=
 \left\{(X_1,\ldots,X_r)\in\mathfrak{su}(V)^r:
             \left(\sum_iX_i^{(i)}\right)C=0\right\}.
\]
The hypothesis in this section is the exact equality
\begin{equation}
 \mathfrak h_C=\{(X,\ldots,X):X\in\mathfrak g\}.
 \label{eq:exact-general-stabilizer}
\end{equation}
All traceless local operators occur in the left side.  Thus the
condition determines the complete local stabilizer, including
operators outside the supplied representation of $\mathfrak g$.
The four-site construction below supplies this condition for
every self-dual irreducible representation of every compact
connected simple group.

Let
\[
 N_G=N_{\mathrm U(V)}(\rho(G)),\qquad
 F_V=N_G/(\mathrm U(1)\rho(G)).
\]
Conjugation identifies $F_V$ with the subgroup of outer
automorphisms of $\mathfrak g$ preserving the isomorphism class
of $V$.  It is finite.  For $v\in N_G$, write
$T_v=v^{\otimes r}|_{S_G}$.  The projective action $[T_v]$ depends
only on the coset of $v$ in $F_V$, since scalar unitaries act by
scalars and $G$ fixes $S_G$ pointwise.

\begin{theorem}[Product operations with arbitrary invariant resources]\label{entry3}\label{orig134-3}
\label{thm:general-resource-routing}
Let $C_1,\ldots,C_t\subseteq S_G$ be nonzero codes satisfying
\eqref{eq:exact-general-stabilizer}, and let
$0\ne R\subseteq S_G^{\otimes s}$ be arbitrary, where $t\ge1$
and $s\ge0$.  Put $m=t+s$ and
$D=(\bigotimes_{a=1}^tC_a)\otimes R$.
A physical product operator $K=\bigotimes_{i=1}^rK_i$ with
$KD\subseteq S_G^{\otimes m}$ either annihilates $D$ or has the
restriction
\begin{equation}
 K|_D=c\Pi_\iota
    \left(\bigotimes_{a=1}^tT_{v_a}|_{C_a}\otimes W|_R\right),
 \label{eq:general-resource-factorization}
\end{equation}
where $c\ne0$, $\iota:\{1,\ldots,t\}\hookrightarrow
\{1,\ldots,m\}$ is an injection, $v_a\in N_G$, and
$W=\bigotimes_iW_i$ is a product of resource unitaries satisfying
$WR\subseteq S_G^{\otimes s}$.
Here $\Pi_\iota$ puts data factor $a$ at output $\iota(a)$ and
the resource factors into the remaining positions.
Every such map is physically realizable up to its scalar.

A separable completely positive operation with this final support
condition is a nonnegative sum of the corresponding conjugations.
Its acceptance probability on $D$ is constant, and all formulas
hold for data jointly entangled with one another and with an
external reference.  The resource may be entangled between any
number of blocks and have an arbitrary pointwise stabilizer.
\end{theorem}

For a proper subspace $C_a$, $T_{v_a}C_a$ may be a different
subspace of $S_G$.  For the full code $C_a=S_G$, every $T_{v_a}$
is a logical unitary.  This distinction accounts for every
allowed outer-automorphism action.

\subsection{Common local operators on an invariant resource}

\begin{lemma}[Common local actions form a scalar algebra]\label{entry4}\label{orig134-4}
\label{lem:common-local-algebra}
Let $r\ge3$ and $0\ne R\subseteq S_G^{\otimes s}$, where $s\ge1$.
Put $W=V^{\otimes s}$ and regard $R\subseteq W^{\otimes r}$.
If operators $A_i\in\operatorname{End}(W)$ satisfy
\[
 A_i^{(i)}P_R=A_j^{(j)}P_R\qquad\text{for all }i,j,
\]
then every $A_i$ is the same scalar multiple of the identity.
\end{lemma}
\begin{proof}
Every vector of $R$ is fixed by the separate collective action
of $G^s$ on its resource blocks.  Its action on one regrouped
physical position is the tensor product of $s$ irreducible
representations, and is irreducible for the product group.
Every normalized vector of $R$ therefore has local marginal
$I_W/\dim W$.  In particular, the map
$A\mapsto A^{(i)}P_R$ is injective for every position.

Let $\mathcal A_R$ be the vector space of tuples $(A_i)_i$
with the displayed common-action property.  We first prove that
it is a commutative unital $*$-subalgebra of
$\bigoplus_i\operatorname{End}(W)$ under componentwise operations.
Take two such tuples $A,B$.  At a fixed site $i$, choose distinct
sites $j,k$, both different from $i$.  Transferring the two
operators through these separate sites gives, on $R$,
\[
 \begin{aligned}
 A_i^{(i)}B_i^{(i)}
   &=A_i^{(i)}B_k^{(k)}
    =B_k^{(k)}A_j^{(j)}\\
   &=A_j^{(j)}B_k^{(k)}
    =B_i^{(i)}A_j^{(j)}
    =B_i^{(i)}A_i^{(i)}.
 \end{aligned}
\]
Full local rank then implies $[A_i,B_i]=0$ as a matrix.
Also
$A_i^{(i)}B_i^{(i)}P_R=B_j^{(j)}A_j^{(j)}P_R
 =A_j^{(j)}B_j^{(j)}P_R$, proving closure under products.
The identity tuple is present.

For adjoints, put $D=A_i^{(i)}-A_j^{(j)}$ and
$\eta=P_R/\dim R$.  The common-action condition gives
$\operatorname{Tr}(\eta D^*D)=0$.
The cross-site commutators vanish, and the local marginals of
$\eta$ are scalar, so
\[
 \operatorname{Tr}\eta[D,D^*]
  =\operatorname{Tr}\eta[A_i,A_i^*]^{(i)}
      +\operatorname{Tr}\eta[A_j,A_j^*]^{(j)}=0.
\]
Hence $\operatorname{Tr}(\eta DD^*)=0$, which implies
$D^*P_R=0$.  Thus $\mathcal A_R$ is closed under adjoints.

Simultaneous conjugation by the local representation of $G^s$
preserves $\mathcal A_R$, because its collective action fixes
$R$.  A connected group acts trivially by $*$-automorphisms on
a finite-dimensional commutative $*$-algebra: such automorphisms
permute the finitely many minimal projections, and continuity
fixes every one of them.  Every $A_i$ consequently commutes with
the local irreducible representation of $G^s$, so Schur's lemma
makes it scalar.  The common-action equality makes those
scalars equal at every position.
\end{proof}

\begin{lemma}[Separation of every data stabilizer]\label{entry5}\label{orig134-5}
\label{lem:general-data-resource-splitting}
Under the hypotheses of Theorem~\ref{thm:general-resource-routing},
the complete traceless local pointwise stabilizer satisfies
\[
 \mathfrak h_D=
        \mathfrak g_1\oplus\cdots\oplus\mathfrak g_t
                 \oplus\mathfrak h_R,
\]
where $\mathfrak g_a$ is the given collective algebra on data
factor $a$.  The equality holds as local operator tuples on the
original physical tensor factors.
\end{lemma}
\begin{proof}
First note that the complex annihilator of any subspace with
scalar local marginals is the complexification of its compact
pointwise stabilizer.  Indeed, if
$D_0=\sum_iD_i^{(i)}$ annihilates the subspace, its normalized
projector $\eta$ satisfies
$\operatorname{Tr}(\eta D_0^*D_0)=0$.
As distinct-site commutators vanish and local marginals are
scalar, $\operatorname{Tr}\eta[D_0,D_0^*]=0$.
Thus $D_0^*$ also annihilates the subspace.  Splitting into
Hermitian and skew-Hermitian parts proves the assertion.

Take one data code $C$ and write $J_C,J_R$ for the two inclusion
maps.  Let $U_i=\operatorname{End}_0(V)$ and
$Z_i=\operatorname{End}_0(W)$, where $W=V^{\otimes s}$ and the
subscript zero denotes trace zero.  Define the actual action maps
\[
 \begin{aligned}
 A:\bigoplus_iU_i&\longrightarrow
       L_C:=\operatorname{Hom}(C,V^{\otimes r}),
       & A((X_i)_i)&=\sum_iX_i^{(i)}J_C,\\
 B_i:Z_i&\longrightarrow
       L_R:=\operatorname{Hom}(R,W^{\otimes r}),
       & B_i(Y)&=Y^{(i)}J_R.
 \end{aligned}
\]
Every $B_i$ is injective.  Hypothesis
\eqref{eq:exact-general-stabilizer} and the preceding
complexification argument identify $\ker A$ with the diagonal
copy of $\mathfrak g_{\mathbb C}$.
Lemma~\ref{lem:common-local-algebra} implies
\[
 \bigcap_i\operatorname{im}(B_i)=0,
\]
because the common local operators are scalar whereas the
$Z_i$ are traceless.

A mixed local relation is an element of
$\bigoplus_i(U_i\otimes Z_i)$ whose image in $L_C\otimes L_R$
vanishes.  Using the injective maps $B_i$, view it in
$(\bigoplus_iU_i)\otimes L_R$.
The kernel of $A\otimes I$ is
$(\operatorname{diag}\mathfrak g_{\mathbb C})\otimes L_R$.
Choose a basis $x_1,\ldots,x_\ell$ of $\mathfrak g_{\mathbb C}$.
An element of this kernel has the same coefficient $z_a\in L_R$
of $x_a$ at every physical position.  Belonging also to
$\bigoplus_i U_i\otimes\operatorname{im}(B_i)$ forces each
$z_a$ into every $\operatorname{im}(B_i)$: apply coordinate
functionals on $U_i$ extending the dual basis of the embedded
$\mathfrak g_{\mathbb C}$.
The intersection is zero, so every mixed relation vanishes.

The pure data, pure resource and mixed local sectors cannot
cancel with one another.  For the Hilbert--Schmidt inner products
induced by the normalized code projectors, $J_C$ is orthogonal
to each $X_i^{(i)}J_C$ with $X_i$ traceless, and similarly for
$J_R$ and the resource.  Their tensor products make these three
sectors orthogonal.  Only the pure data and pure resource
annihilators remain, proving
$\mathfrak h_{C\otimes R}=\mathfrak g\oplus\mathfrak h_R$.
The case $s=0$ has no mixed or resource sector.
Iterating the one-data assertion proves the result for every
number of data factors, since the remaining factors always form
a subspace of a tensor power of $S_G$.
\end{proof}

\begin{researchquestion}\label{entry6}\label{orig134-6}
For a prescribed semisimple pointwise stabilizer with repeated simple factors, which subgroups of its outer automorphism group occur as reversible logical gates on invariant codes?
\end{researchquestion}

\subsection{Recovery of the physical data factors}

\begin{proof}[Proof of Theorem~\ref{thm:general-resource-routing}]
All vectors in the input and output supports have full scalar
one-party marginals.  A singular local factor would force every
nonzero output to have a rank-deficient marginal at that position.
Thus a nonzero branch has every local factor invertible.
Normalize each positive local polar factor to
determinant one and write $K=cUe^H$, where $H$ is a sum of
traceless Hermitian local operators.  The function
$\log\operatorname{Tr}(\eta_De^{2xH})$ has zero derivative at
zero and one by the scalar local marginals.  Its second derivative
is a nonnegative variance.  Faithfulness of $\eta_D=P_D/\dim D$
then gives $HD=0$, hence $K|_D=cU|_D$.

Pull the $m$ collective output copies of $\mathfrak g$ back by
$U$.  Their images lie in the exact direct sum in
Lemma~\ref{lem:general-data-resource-splitting}.
For every data ideal $\mathfrak g_a$, the projection of one
output simple algebra is either zero or an automorphism.
At most one output has nonzero projection to that ideal, because
different output algebras commute.
At least one does: otherwise the associative algebra generated
by all output algebras would act trivially on data factor $a$,
although their local representation is irreducible on
$V^{\otimes m}$ and generates its full matrix algebra.
Call the unique output $\iota(a)$.

Let $\lambda\ne0$ be the highest weight of $V$.
At a fixed physical position, an output with at least one data
projection acts as a sum of the corresponding data representations,
twisted by automorphisms, and a resource representation.
The same representation is a direct sum of copies of $V$.
If $\mu$ is a highest weight of an irreducible resource summand,
the tensor product contains the highest weight
\[
 \mu+\sum_{a:\,\iota(a)=b}\alpha_a(\lambda).
\]
Here $\alpha_a(\lambda)$ is obtained from $\lambda$ by a
Dynkin-diagram automorphism.  Define $h(\nu)$ to be the sum of
the coefficients of a dominant weight $\nu$ in the basis of
fundamental weights.  Diagram automorphisms preserve $h$,
$h(\lambda)>0$, and $h(\mu)\ge0$.
Since every constituent has highest weight $\lambda$, we obtain
\[
 h(\mu)+\#\{a:\iota(a)=b\}\,h(\lambda)=h(\lambda).
\]
There is exactly one data factor, and $\mu=0$.
Moreover $\alpha_a(\lambda)=\lambda$.
Thus $\iota$ is injective, no resource generator contributes to
an output carrying data, and its data automorphism preserves
$V$ up to unitary equivalence.

Choose $v_a\in\mathrm U(V)$ with
$\alpha_a(X)=v_a^*Xv_a$ on the represented Lie algebra.
It normalizes the connected image of $G$, so $v_a\in N_G$.
The same $v_a$ works at all physical positions, since the data
ideal is the actual collective one.
Irreducibility makes the associative algebra of each data ideal
$\operatorname{End}(V)$.  Taking its commutant therefore gives
\[
 U_i=\Pi_\iota(v_1\otimes\cdots\otimes v_t\otimes W_i)
\]
with a resource unitary $W_i$.
On $D$ this is precisely \eqref{eq:general-resource-factorization}.
The final support condition implies $WR\subseteq S_G^{\otimes s}$.
The stated operators themselves give the converse.

For separable maps, positivity on a faithful input again forces
every product Kraus branch to satisfy the same support condition.
Each branch is a scalar multiple of an isometry on $D$, proving
constant acceptance probability.  Tensoring the operator identity
with any reference identity proves all reference-system assertions.
\end{proof}

\subsection{A sharp uniform bound on reversible logical gates}

Assume the full singlet code $C=S_G$ has dimension $D\ge2$ and
satisfies \eqref{eq:exact-general-stabilizer}.  Let $\Gamma$ be
the projective logical image of $F_V$ on $C$.

\begin{theorem}[At most six reversible gates on one block]\label{entry7}\label{orig134-7}
\label{thm:six-logical-gates}
Allow arbitrary finite entangled resources in powers of $C$,
separable accepted operations, and discarding blocks after the
complete output has returned to the singlet sectors.
The exact projective group of unitary logical operations on one
unknown data block is $\Gamma$, and
\[
 |\Gamma|\le |F_V|\le |\operatorname{Out}(\mathfrak g)|\le6.
\]
For $t$ unknown copies, the exact group is
$\Gamma\wr S_t=\Gamma^t\rtimes S_t$.
Every group element has a physical product-unitary implementation
without a resource.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:general-resource-routing} gives a channel on one
retained output of the form
\[
 \mathcal N(X)=\sum_{\gamma\in\Gamma}
          a_\gamma T_\gamma XT_\gamma^*
                +\operatorname{Tr}(X)\sigma,
 \quad a_\gamma\ge0,\quad\sigma\succeq0,\quad
       \sum_\gamma a_\gamma+\operatorname{Tr}\sigma=1.
\]
Conversely every displayed channel is realizable when the resource
may be chosen: prepare one extra block in the normalized replacement
state and choose classically between the indicated collective
normalizer actions and a whole-block swap.  A zero replacement
term needs no such block.
The Choi matrix~\cite{Choi} of a unitary channel has rank one.
A nonzero replacement term has Choi rank at least $D\ge2$.
Positivity therefore excludes the replacement term and makes
every nonzero unitary summand proportional to the same logical
unitary.  This yields precisely $\Gamma$.

For $t$ copies, any branch discarding an unknown data factor
loses that factor's arbitrary entanglement with a reference,
and cannot be proportional to a unitary channel on the full
data tensor product.  Equivalently, its Choi matrix has rank at
least $D$.  Positivity again excludes every such branch.
All remaining branches permute the data factors and act by one
$\Gamma$ element on each, giving $\Gamma\wr S_t$.
The permutation action and projective product action are faithful
when $D\ge2$: a nontrivial permutation cannot equal a product
of local unitaries on the entire tensor power, and a product
acting as a scalar has scalar factors.  Physical copy permutations
and collective normalizer unitaries realize all group elements.

Conjugation embeds $N_G/(\mathrm U(1)\rho(G))$ into
$\operatorname{Out}(\mathfrak g)$: an inner action can be removed
by an element of $\rho(G)$, and Schur's lemma leaves a scalar.
Conversely every outer automorphism preserving $V$ has a unitary
intertwiner and lies in this normalizer quotient.
The outer automorphism group is the automorphism group of the
connected Dynkin diagram.  Its order is at most two except in
type $D_4$, where it is $S_3$ \cite{c134-Samelson}.
This proves the uniform bound.
\end{proof}

For a proper code $C\subseteq S_G$ satisfying
\eqref{eq:exact-general-stabilizer}, the corresponding one-block
group is the projective image of those normalizer elements whose
collective actions preserve $C$.  It obeys the same bound.

\begin{corollary}[The complete one-output channel class]\label{entry8}\label{orig134-8}
\label{cor:general-one-output-channels}
Under the hypotheses and operation class of
Theorem~\ref{thm:six-logical-gates}, every conditional channel
from one unknown block to one retained output has the form
\[
 \begin{gathered}
 \mathcal N(X)=\sum_{\gamma\in\Gamma}a_\gamma
           T_\gamma XT_\gamma^*+\operatorname{Tr}(X)\sigma,\\
 a_\gamma\ge0,\qquad\sigma\succeq0,\qquad
       \sum_\gamma a_\gamma+\operatorname{Tr}\sigma=1.
 \end{gathered}
\]
Every displayed channel is attained by a choice of resource.
For a fixed resource, the possible replacement states satisfy
the resource conversion condition in
Theorem~\ref{thm:general-resource-routing}.
\end{corollary}
\begin{proof}
The first paragraph of the proof of
Theorem~\ref{thm:six-logical-gates} establishes both necessity
and attainability.  Tracing the operator factorization leaves
a normalizer channel precisely when the data is routed to the
retained output; every other branch has an input-independent
state there.
\end{proof}

\begin{corollary}[Exact and approximate return of resource marginals]\label{entry9}\label{orig134-9}
\label{cor:general-resource-marginals}
Suppose additionally that $\Gamma$ is trivial.
Let $\mathcal N$ be the conditional channel on the designated
data output, with an arbitrary entangled mixed resource in
$s$ blocks.  If every resource output marginal returns exactly
to its initial value for every data input, then
$\mathcal N=\operatorname{id}_C$, including every reference.
If resource marginal $j$ instead returns within trace distance
$\varepsilon_j$ uniformly over data inputs, then
\[
 \tfrac12\|\mathcal N-\operatorname{id}_C\|_\diamond
       \le\min\{1,\,2\textstyle\sum_{j=1}^s\varepsilon_j\}.
\]
All output blocks still return exactly to the invariant sector.
\end{corollary}
\begin{proof}
Let $a_j$ be the probability that a branch routes the unknown
data to resource output $j$.  Since every normalizer action is
projectively trivial, that marginal is
$a_j\rho+(1-a_j)\eta_j$ for a fixed state $\eta_j$.
For two orthogonal data states its trace distance is exactly
$a_j$.  Comparing both with the prescribed initial resource
marginal gives $a_j\le2\varepsilon_j$.
If $a_0$ is the probability of retaining the data at its
designated output, then $1-a_0=\sum_ja_j$.
Corollary~\ref{cor:general-one-output-channels} makes
$\mathcal N$ a mixture of the identity, with weight $a_0$,
and a replacement channel.  Its normalized diamond distance
from the identity is at most $1-a_0$, giving the bound.
Exact return sets every $a_j$ to zero and preserves the data
and reference jointly.  This uses only the individual output
marginals, with no assumption on their correlations.
\end{proof}

\begin{corollary}[The exact error for a traceless unitary]\label{entry10}\label{orig134-10}
\label{cor:general-traceless-unitary-error}
If $\Gamma$ is trivial and $D=\dim C\ge2$, then for every
traceless unitary $U$ on $C$,
\[
 \inf_{\mathcal N}\tfrac12
       \|\mathcal N-\operatorname{Ad}_U\|_\diamond
          =1-D^{-2},
\]
where the infimum allows every finite entangled invariant
resource and every accepted separable operation with exact
final sector return before discard.  One maximally mixed
logical resource and a whole-block swap attain the infimum.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:general-one-output-channels} gives
$\mathcal N(X)=aX+\operatorname{Tr}(X)\sigma$ with
$\operatorname{Tr}\sigma=1-a$.
On a maximally entangled data--reference state, the overlap
with the target unitary state is
$a|\operatorname{Tr}U|^2/D^2+(1-a)/D^2\le D^{-2}$.
The projector onto the target state therefore gives normalized
trace distance at least $1-D^{-2}$, and hence that lower bound
on the diamond distance.
The replacement channel $\mathcal D(X)=\operatorname{Tr}(X)I_C/D$
satisfies
$\tfrac12\|\mathcal D-\operatorname{Ad}_U\|_\diamond=1-D^{-2}$.
The exact norm calculation is proved in
Corollary~\ref{cor:traceless-unitary-error-barrier} below and
uses only the dimension of $C$.  A whole-block swap with the
resource $I_C/D$ implements $\mathcal D$.
\end{proof}

Triviality of $F_V$ is sufficient for these last two corollaries.
In particular
$\operatorname{Out}(\mathfrak{su}(2))$ is trivial, so all spin
representations are included.  More generally the
same conclusion holds for simple types $B,C,G_2,F_4,E_7,E_8$,
and for any representation in the remaining types whose highest
weight has trivial diagram stabilizer.

\section{Four sites for every self-dual irreducible representation}
\label{sec:four-site-self-dual}

Let $G$ be a compact connected group with simple Lie algebra, and let
$V$ be a nontrivial irreducible unitary representation which is
self-dual.  Write $d=\dim V$, let $\mathfrak g\subseteq\mathfrak{su}(V)$
be the image of the compact Lie algebra, and put
\[
 C=(V^{\otimes4})^G.
\]
The traceless pointwise local stabilizer is
\[
 \mathfrak h_C=\left\{(X_1,X_2,X_3,X_4)\in\mathfrak{su}(V)^4:
       \left(\sum_{i=1}^4X_i^{(i)}\right)C=0\right\}.
\]

\begin{theorem}[Four-site realization]\label{entry11}\label{orig134-11}
\label{thm:four-site-self-dual}
For every such representation,
\[
 \dim C\ge2,\qquad
 \mathfrak h_C=\{(X,X,X,X):X\in\mathfrak g\}.
\]
More strongly, the corresponding equality over $\mathbb C$ is
already forced by three invariant pair-product vectors and one
invariant Casimir vector.  Thus the conclusion does not require
a multiplicity-free decomposition of $\operatorname{End}(V)$.
\end{theorem}

\begin{proof}
Self-duality and irreducibility supply a nonzero invariant vector
$\Omega\in V\otimes V$ with invertible coefficient matrix $J$.
Schur's lemma gives $J^{\mathsf T}=\epsilon J$, where
$\epsilon\in\{1,-1\}$.  Define
\[
 \tau(A)=JA^{\mathsf T}J^{-1}.
\]
Then $\tau^2=1$, $\operatorname{Tr}\tau(A)=\operatorname{Tr}A$, and
\[
 (I\otimes A)\Omega=(\tau(A)\otimes I)\Omega.
\]
The map $A\mapsto(A\otimes I)\Omega$ is an isomorphism from
$\operatorname{End}(V)$ to $V\otimes V$.
After normalization, each one-factor marginal of $\Omega$ is
$I/d$, by irreducibility.  The pair product
$\Omega_{12}\Omega_{34}$ has a pure reduced state on positions
$1,2$, whereas $\Omega_{13}\Omega_{24}$ has reduced state
$I/d^2$ there.  Since $d\ge2$, these vectors are linearly
independent, proving $\dim C\ge2$.

Suppose $X_i\in\mathfrak{sl}(V)$ and
$\sum_iX_i^{(i)}$ annihilates $C$.  Apply it first to
$\Omega_{12}\Omega_{34}$.  Under the preceding isomorphism on
the two pairs, the resulting equation is
\[
 (X_1+\tau X_2)\otimes I
       +I\otimes(X_3+\tau X_4)=0.
\]
Taking a partial trace and using the trace-zero hypotheses gives
\[
 X_2=-\tau X_1,\qquad X_4=-\tau X_3.
\]
The two other invariant pair products
$\Omega_{13}\Omega_{24}$ and $\Omega_{14}\Omega_{23}$ give the
analogous identities.  Together they imply
\[
 X_1=X_2=X_3=X_4=X,\qquad \tau X=-X.
\]
In particular the collective action of $X$ fixes $\Omega$.

Let $\mathfrak g_{\mathbb C}$ denote the complexified represented
Lie algebra.  Its trace form $(A,B)\mapsto\operatorname{Tr}(AB)$
is nondegenerate: it is negative definite on the faithful compact
real image.  Choose dual bases $T_a,T^a$ for this form.  The vector
\[
 \Psi=\sum_a
    ((T_a\otimes I)\Omega)_{12}\otimes
    ((T^a\otimes I)\Omega)_{34}
\]
belongs to $C$, because the inverse trace form is invariant under
the adjoint action.  Since the collective $X$ fixes $\Omega$,
its action on $\Psi$, after the two pair identifications, is
\[
 \sum_a [X,T_a]\otimes T^a
       +T_a\otimes[X,T^a]=0.
\]
Project the first tensor factor to
$\operatorname{End}(V)/\mathfrak g_{\mathbb C}$.
The second sum disappears, and linear independence of the $T^a$
gives $[X,T_a]\in\mathfrak g_{\mathbb C}$ for every $a$.
Thus $\operatorname{ad}X$ restricts to a derivation of
$\mathfrak g_{\mathbb C}$.

Every derivation of a semisimple Lie algebra in characteristic zero
is inner, so there is $Y\in\mathfrak g_{\mathbb C}$ with
$[X-Y,\mathfrak g_{\mathbb C}]=0$.  Irreducibility and Schur's lemma
make $X-Y$ scalar.  Both $X$ and $Y$ have trace zero, so $X=Y$.
This proves that the complex traceless pointwise stabilizer is the
diagonal copy of $\mathfrak g_{\mathbb C}$.  Its intersection with
$\mathfrak{su}(V)^4$ is the diagonal compact algebra.  The opposite
inclusion follows from the definition of $C$.
\end{proof}

\begin{remark}
The proof uses semisimplicity of the represented Lie algebra and
irreducibility of $V$.  It therefore also proves the same equality
for a self-dual irreducible representation of a compact connected
semisimple group, with $\mathfrak g$ interpreted as its image.
Simplicity is used separately in the ensuing routing theorem.
\end{remark}

\begin{corollary}[Every logical dimension on four physical sites]\label{entry12}\label{orig134-12}
\label{cor:four-site-every-spin}
For each integer $d\ge2$, let $V_{(d-1)/2}$ be the $d$-dimensional
spin-$(d-1)/2$ representation of $\mathrm{SU}(2)$.  Then
\[
 C_d=(V_{(d-1)/2}^{\otimes4})^{\mathrm{SU}(2)}
\]
has dimension $d$ and traceless pointwise local stabilizer equal
to the collective represented $\mathfrak{su}(2)$.  Hence four
physical $d$-level systems encode one logical $d$-level system
in this singlet space, for every $d$.
\end{corollary}

\begin{proof}
Every irreducible representation of $\mathrm{SU}(2)$ is self-dual.
The Clebsch--Gordan decomposition is
\[
 V_j\otimes V_j=\bigoplus_{\ell=0}^{2j}V_\ell,
\]
with each summand occurring once.  A tensor product
$V_\ell\otimes V_k$ has a one-dimensional invariant subspace when
$\ell=k$ and has none otherwise.  Grouping the four factors into
two pairs therefore gives
\[
 \dim(V_j^{\otimes4})^{\mathrm{SU}(2)}=2j+1.
\]
The stabilizer assertion follows from
Theorem~\ref{thm:four-site-self-dual}.
\end{proof}

\begin{remark}[Collective normalizers for the spin codes]
Every automorphism of $\mathfrak{su}(2)$ is inner.  If a unitary on
$V_j$ normalizes the represented Lie algebra, an element of the
represented $\mathrm{SU}(2)$ induces the same automorphism.
Their quotient commutes with the irreducible representation and
is therefore a scalar.  Its collective action on $C_d$ is scalar.
Consequently the normalizer freedom in the general routing theorem
induces the identity logical channel on these codes.
\end{remark}

\section{Triality attains the bound six}
\label{sec:triality-sharpness}

Take $G=\mathrm{Spin}(8)$ and let $V=\mathfrak{so}_8(\mathbb C)$
be its $28$-dimensional adjoint representation, equipped with the
unitary structure from its compact real form.
The representation is irreducible and self-dual.
Theorem~\ref{thm:four-site-self-dual} therefore applies to
\[
 C=(V^{\otimes4})^G.
\]
Every compact Lie algebra automorphism of $\mathfrak{so}_8$ is
unitary for the negative Killing form and normalizes the adjoint
group.  Its collective action is a permitted physical operation
on the four sites.  We now check that all six outer automorphisms
act projectively distinctly on $C$.

\begin{theorem}[Sharpness by triality]\label{entry13}\label{orig134-13}
\label{thm:triality-sharp-six}
For the preceding four-site adjoint code, the projective logical
image $\Gamma$ is $S_3$.  Consequently it has exactly six
reversible one-block gates under the full entangled-resource
operation class, and exactly $S_3\wr S_t$ on $t$ unknown blocks.
\end{theorem}
\begin{proof}
Use Cartan coordinates $x=(x_1,x_2,x_3,x_4)$, in which the roots
of type $D_4$ are $\pm e_i\pm e_j$ for $i\ne j$.
Put
\[
 u=\sum_i x_i^2,\qquad v=\sum_i x_i^4,\qquad
 w=x_1x_2x_3x_4,\qquad q=v-\tfrac12u^2.
\]
These functions are restrictions of invariant polynomials on
$\mathfrak{so}_8$: for an $8$ by $8$ skew-symmetric matrix $X$,
use
\[
 u(X)=-\tfrac12\operatorname{Tr}(X^2),\qquad
 v(X)=\tfrac12\operatorname{Tr}(X^4),\qquad
 w(X)=\operatorname{Pf}(X).
\]
The three quartics $u^2,q,w$ are linearly independent.

Consider the two orthogonal root-system automorphisms
\[
 S=\operatorname{diag}(1,1,1,-1),\qquad
 H=\frac12
 \begin{pmatrix}
 1&1&1&1\\
 1&1&-1&-1\\
 1&-1&1&-1\\
 1&-1&-1&1
 \end{pmatrix}.
\]
Both preserve the set of roots $\{\pm e_i\pm e_j\}$.
Every root-system automorphism is a product of a Weyl-group
element and a diagram automorphism, and lifts to a compact Lie
algebra automorphism \cite{c134-Samelson}.
Substitution gives
\[
 \begin{array}{c|ccc}
       &u^2&q&w\\\hline
 S^*   &u^2&q&-w\\
 H^*   &u^2&-q/2+6w&q/8+w/2.
 \end{array}
\]
The formulas for the invariant polynomials themselves follow
from these Cartan restrictions: conjugates of regular semisimple
Cartan elements are dense in the complex Lie algebra.
These are the usual quartic actions of triality; explicit
matrix-level formulas are given in \cite{c134-SchaposnikSchulz}.

On the two-dimensional span of $q,w$, the actions are
\[
 A=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 B=\begin{pmatrix}-1/2&6\\1/8&1/2\end{pmatrix}.
\]
They satisfy $A^2=B^2=I$, $(AB)^3=I$, and $AB\ne I$.
The six matrices $I,A,B,AB,BA,ABA$ are distinct, so they give
a faithful copy of $S_3$.

Polarization identifies each invariant quartic with a symmetric
invariant four-tensor.  The Killing form identifies $V^*$ with
$V$ equivariantly under all these automorphisms, placing those
tensors in the actual code $C$.
If an outer automorphism acted as a scalar on all of $C$, its
action on the nonzero tensor from $u^2$ would make that scalar
one.  Its action on the $q,w$ tensors would then be the identity,
which by the faithful two-dimensional representation forces
the identity outer automorphism.
Thus all six elements act projectively distinctly on $C$.
The upper bound and the complete entangled-resource gate
classification follow from Theorem~\ref{thm:six-logical-gates}.
\end{proof}

\begin{researchquestion}\label{entry14}\label{orig134-14}
If the output is within trace distance $\varepsilon$ of the invariant sector uniformly over inputs, does the six-gate theorem admit a stability bound independent of the number of resource blocks?
\end{researchquestion}

\section{The covariance partition of a singlet code}
\label{sec:covariance-foundations}

Put $V=\mathbb C^n$ and
\[
 \mathcal S_{n,r}=\{\psi\in V^{\otimes r}:
           g^{\otimes r}\psi=\psi\text{ for all }g\in\mathrm{SU}(n)\}.
\]
For a nonzero code $C\subseteq\mathcal S_{n,r}$ let $P$ be its
orthogonal projector and $\rho=P/\dim C$ its maximally mixed state.
If $X$ acts on $V$, write $X^{(i)}$ for its action at position $i$.

\begin{lemma}[The one-copy structure]\label{entry15}\label{orig134-15}
\label{lem:one-copy-covariance}
There is a unique partition $\mathcal A$ of the physical positions
with the following properties.  The Lie algebra of traceless local
anti-Hermitian sums annihilating $C$ consists of the tuples
$(X_i)_{i=1}^r$ that are constant on each $A\in\mathcal A$.
Each part fixes the code by its independent collective
$\mathrm{SU}(n)$ action, $n$ divides $|A|$, and
\[
 C\subseteq\bigotimes_{A\in\mathcal A}\mathcal S_{n,|A|}.
\]
For traceless Hermitian $X,Y$ the covariance is
\[
 \operatorname{Tr}(\rho X^{(i)}Y^{(j)})
      =R_{ij}\operatorname{Tr}(XY),
\]
where $R$ is real symmetric positive semidefinite,
$R_{ii}=1/n$, its off-block entries vanish, and
$\ker(R|_A)=\mathbb R\mathbf1_A$ for every part $A$.
Every single-site compression satisfies
\[
 PX^{(i)}P=(\operatorname{Tr}X/n)P.
\]
The parts of $\mathcal A$ are the connected components of the
graph with edge $ij$ when $R_{ij}\ne0$.
\end{lemma}
\begin{proof}
Let $\mathfrak g=\mathfrak{su}(n)$ and define
\[
 \mathfrak h=\{(X_i)\in\mathfrak g^r:
                    (\sum_iX_i^{(i)})C=0\}.
\]
This is a Lie algebra, contains the diagonal $\mathfrak g$,
and is invariant under its adjoint action.  The real adjoint
representation of $\mathfrak g$ is absolutely irreducible:
its complexification is the adjoint representation of the simple
algebra $\mathfrak{sl}_n(\mathbb C)$.  Its commuting endomorphisms
are therefore real scalars.  The orthogonal projection onto
$\mathfrak h$ has scalar blocks in the $r$ copies of this
representation, giving $\mathfrak h=\mathfrak g\otimes W$
for a real subspace $W\subseteq\mathbb R^r$.

The diagonal algebra gives $\mathbf1\in W$.  The identity
\[
 [X\otimes v,Y\otimes w]=[X,Y]\otimes(v\circ w)
\]
and $[\mathfrak g,\mathfrak g]=\mathfrak g$ imply that $W$ is
closed under coordinatewise multiplication.  Every unital
subalgebra of $\mathbb R^r$ is the algebra of functions constant
on a unique partition: declare $i\sim j$ when $w_i=w_j$ for
all $w\in W$, choose an element taking distinct values on the
equivalence classes, and apply Lagrange interpolation to obtain
their indicator functions.  This gives $\mathcal A$.

Exponentiating its collective generators shows that every part
fixes $C$ pointwise.  The central element $e^{2\pi i/n}I$ acting
on a part then implies $n\mid |A|$, and independent invariance
gives the displayed tensor-product containment.  Averaging an
arbitrary single-site operator under the collective action gives
the single-site compression formula, and in particular each
one-site marginal of $\rho$ is $I/n$.

Invariance under collective conjugation makes the bilinear
covariance of traceless Hermitian matrices a scalar multiple of
$\operatorname{Tr}(XY)$.  For distinct sites the matrices commute,
so these scalars are real and symmetric.  The one-site marginal
gives $R_{ii}=1/n$.  For real $v$ and a traceless Hermitian $X$
with $\operatorname{Tr}X^2=1$,
\[
 v^TRv=\operatorname{Tr}\rho(\sum_i v_iX^{(i)})^2\ge0.
\]
It vanishes precisely when this operator annihilates $C$.
Collective irreducibility makes the condition independent of
the chosen $X$, so $\ker R=W$.  Independent rotations on distinct
parts force their two-site marginal to be $I/n^2$, proving the
off-block vanishing.  Thus the kernel on each block is exactly
the constants.  If its nonzero-entry graph split, the constant
vector on one graph component would supply another kernel
vector, a contradiction.  This proves the last assertion.
\end{proof}

If $|A|=2$, the divisibility condition and $n\ge2$ give $n=2$.
The corresponding singlet space is one-dimensional.  Hence
$C$ factors as that fixed singlet pair tensored with a code on
the remaining positions.  These factors are the only exceptional
blocks in the higher-copy covariance argument.

Every tensor factorization of $C$ across physical positions is
already a factorization across unions of the parts $A$.
Indeed, if $C=D\otimes E$ and a collective rotation fixes every
vector of $C$, its restrictions to $D$ and $E$ are inverse scalar
characters.  The connected group $\mathrm{SU}(n)$ has no
nontrivial scalar characters, so each factor is itself fixed.
The indicator of its sites belongs to $W$ and is a union of
parts $A$.  Consequently the finest code factorization used
below is intrinsic to the original physical tensor product.

\section{Arbitrary entangled singlet resources}
\label{sec:arbitrary-entangled-resources}

Let $V=\mathbb C^n$, where $n\ge2$, and write
$S=(V^{\otimes r})^{\mathrm{SU}(n)}$ for the collective singlet
space at $r$ physical positions.  We assume $r\ge3$.
For a nonzero subspace $C\subseteq S$, let $P_C$ be its orthogonal
projector and define its covariance matrix $A_C$ by
\[
 \operatorname{Tr}\bigl((P_C/\dim C)X^{(i)}Y^{(j)}\bigr)
       =(A_C)_{ij}\operatorname{Tr}(XY),
 \qquad \operatorname{Tr}X=\operatorname{Tr}Y=0.
\]
We call the covariance connected when
$\ker A_C=\mathbb C\mathbf 1$.  The matrix is positive
semidefinite, has diagonal $1/n$, and kills $\mathbf 1$.
These assertions follow from collective invariance and the
sum-of-local-generators equation.  The full singlet space has
\[
 (A_S)_{ii}=1/n,\qquad (A_S)_{ij}=-1/[n(r-1)]\quad(i\ne j),
\]
so its covariance is connected.

Fix $t\ge1$ data codes $0\ne C_a\subseteq S$ with connected
covariance, and an arbitrary nonzero resource subspace
$R\subseteq S^{\otimes s}$, where $s\ge0$.
Put $m=t+s$ and
\[
 D=C_1\otimes\cdots\otimes C_t\otimes R.
\]
The resource subspace may contain arbitrary entanglement between
its $s$ blocks, including fixed singlet-pair factors.  At physical
position $i$ the local system is $V^{\otimes m}$.
For an injection $\iota:\{1,\ldots,t\}\hookrightarrow
\{1,\ldots,m\}$, let $\Pi_\iota$ move data block $a$ to output
block $\iota(a)$ and put the resource factors, in their original
order, into the remaining output positions.

\begin{theorem}[Every unknown block is transmitted intact]\label{entry16}\label{orig134-16}
\label{thm:arbitrary-singlet-resource-routing}
Let $K=\bigotimes_{i=1}^r K_i$, with
$K_i\in\operatorname{End}(V^{\otimes m})$, satisfy
\[
 KD\subseteq S^{\otimes m}.
\]
Then either $KD=0$, or there are a nonzero scalar $c$, an injection
$\iota$, and unitaries $W_i\in\mathrm U(V^{\otimes s})$ such that,
with $W=\bigotimes_iW_i$,
\begin{equation}
 \begin{gathered}
 WR\subseteq S^{\otimes s},\\
 K|_D=c\Pi_\iota\bigl(I_{C_1\otimes\cdots\otimes C_t}\otimes W|_R\bigr).
 \end{gathered}
 \label{eq:resource-product-factorization}
\end{equation}
Conversely every displayed map has a physical product-unitary
implementation, up to its scalar.  Thus arbitrary entanglement
among the resource blocks cannot couple, measure or transform
any of the unknown connected-covariance data blocks when every
output block returns to the singlet sector.

A separable completely positive map taking one faithful state
on $D$ into $S^{\otimes m}$ is a nonnegative sum of the
conjugations in the displayed formula.  Its trace multiplier on
$\operatorname{End}(D)$ is constant.  The formula holds on the
full data tensor product, including data states entangled with
one another and with an arbitrary external reference.
\end{theorem}

The theorem concerns the final accepted map.  Intermediate
states of a finite-round LOCC protocol may leave the singlet
sector.  The final output has the same $m$ blocks, each in $S$;
blocks may be discarded after this return.  A protocol which
consumes blocks before returning them to $S$ has a different
output condition.

\subsection{The covariance obstruction to an interaction}

\begin{lemma}[A mixed Gram matrix]\label{entry17}\label{orig134-17}
\label{lem:connected-mixed-gram}
Let $A,B\succeq0$ be $r$ by $r$ matrices, with
$\ker A=\mathbb C\mathbf1$ and every diagonal entry of $B$
positive.  If $\operatorname{rank}B\ge2$, then
$A\circ B\succ0$, where $\circ$ denotes entrywise product.
\end{lemma}
\begin{proof}
Write $A_{ij}=\langle v_i,v_j\rangle$ and
$B_{ij}=\langle w_i,w_j\rangle$.  The only relation among the
$v_i$ is $\sum_i v_i=0$.  If
$\sum_i z_i v_i\otimes w_i=0$, comparison in the basis
$v_1,\ldots,v_{r-1}$ gives
$z_iw_i=z_rw_r$ for every $i<r$.
If any coefficient vanishes, every coefficient vanishes because
each $w_i$ is nonzero.  Otherwise all the $w_i$ are proportional,
contradicting $\operatorname{rank}B\ge2$.
The tensors $v_i\otimes w_i$ are therefore independent, and their
Gram matrix is $A\circ B$.
\end{proof}

For a nonempty subset $T\subseteq\{1,\ldots,s\}$, let
\[
 \mathcal V_T=\bigotimes_{a\in T}\mathfrak{sl}(V)
             \otimes\bigotimes_{a\notin T}\mathbb C I
       \subseteq\operatorname{End}(V^{\otimes s}).
\]
Under conjugation by $\mathrm{SU}(n)^s$, these are pairwise
inequivalent irreducible complex representations.  Each occurs
with multiplicity one in the local operator algebra.  The
normalized projector on $R$ is invariant under this group.
Schur's lemma therefore makes its site covariance on
$\mathcal V_T$ a scalar matrix $B_T$: for Hilbert--Schmidt
orthonormal Hermitian basis elements $X,Y$ of this real operator
space,
\[
 \operatorname{Tr}\bigl((P_R/\dim R)X^{(i)}Y^{(j)}\bigr)
       =(B_T)_{ij}\langle X,Y\rangle_{\mathrm{HS}}.
\]
Different $T$ are orthogonal.  Each $B_T$ is positive semidefinite
and has positive constant diagonal, because every vector in
$S^{\otimes s}$ has reduced density matrix $I/n^s$ at each
physical position.

\begin{lemma}[Resource covariance cannot have rank one]\label{entry18}\label{orig134-18}
\label{lem:resource-rank-one-impossible}
For every nonzero $R\subseteq S^{\otimes s}$, every nonempty $T$,
and any three or more physical positions, the corresponding
principal submatrix of $B_T$ has rank at least two.
\end{lemma}
\begin{proof}
Suppose a principal submatrix on at least three positions has
rank one.  Its positive diagonal and Gram realization imply,
for three distinct positions $i,j,k$, nonzero scalars $a,b$ with
\begin{equation}
 \begin{gathered}
 X^{(i)}P_R=aX^{(j)}P_R,\qquad X^{(i)}P_R=bX^{(k)}P_R\\
 \text{for every }X\in\mathcal V_T.
 \end{gathered}
 \label{eq:rank-one-local-transfers}
\end{equation}
Indeed the squared Hilbert--Schmidt norm of each difference is
the corresponding zero quadratic form in $B_T$; faithfulness of
$P_R/\dim R$ turns that zero into the displayed operator equation.
The scalars depend only on the positions, since the covariance
matrix is the same for every unit vector in $\mathcal V_T$.

Choose Hermitian $X,Y\in\mathcal V_T$ with $[X,Y]\ne0$.
Such a choice exists: use noncommuting traceless Hermitian
operators in one factor and the same nonzero traceless Hermitian
operator in every other factor of $T$.
For $\psi\in R$, transfer $Y^{(i)}$ to position $k$ and
$X^{(i)}$ to position $j$ in the first product, and reverse these
transfers in the second.  Operators at distinct positions commute,
so
\[
 X^{(i)}Y^{(i)}\psi
  =abY^{(k)}X^{(j)}\psi
  =abX^{(j)}Y^{(k)}\psi
  =Y^{(i)}X^{(i)}\psi.
\]
Thus $[X,Y]^{(i)}\psi=0$ for every $\psi\in R$.
Every nonzero $\psi\in R$ has the full-rank local marginal
$I/n^s$ after normalization.  Consequently
\[
 \|[X,Y]^{(i)}\psi\|^2
   =\frac{\|\psi\|^2}{n^s}
       \operatorname{Tr}([X,Y]^*[X,Y])>0,
\]
a contradiction.
\end{proof}

For a code $E$ in $r$ parties, let $\mathfrak h_E$ denote its
pointwise local stabilizer Lie algebra with each local generator
traceless.  We use skew-Hermitian generators, so
\[
 \mathfrak h_E=\left\{(H_1,\ldots,H_r):
    H_i\in\mathfrak{su}(\text{local space}),\quad
    \left(\sum_iH_i^{(i)}\right)E=0\right\}.
\]
Let $\mathfrak g_a\cong\mathfrak{su}(n)$ act collectively on
data block $a$.

\begin{lemma}[The data simple ideals split from every resource]\label{entry19}\label{orig134-19}
\label{lem:data-resource-lie-splitting}
For the preceding data and resource,
\[
 \mathfrak h_D=
       \mathfrak g_1\oplus\cdots\oplus\mathfrak g_t
            \oplus\mathfrak h_R.
\]
The equality is the actual equality of local operator tuples on
the given physical tensor factors.
\end{lemma}
\begin{proof}
First take $t=1$.  Use the faithful state
$(P_C/\dim C)\otimes(P_R/\dim R)$ on $D$ and decompose local
operators under $\mathrm{SU}(n)^{s+1}$.
The sectors acting only on data have covariance $A_C$; its kernel
is precisely the collective data algebra.
The sectors acting only on the resource give exactly
$\mathfrak h_R$.
A sector acting nontrivially on data and on resource support $T$
has covariance $A_C\circ B_T$, up to a positive normalization.
Lemmas~\ref{lem:connected-mixed-gram} and
\ref{lem:resource-rank-one-impossible} make this covariance
positive definite.  Hence it contains no pointwise stabilizer.
Orthogonality of the sectors excludes cancellations between them.
This proves the equality for one data block.

For several data blocks, regard all but the first as part of
one resource subspace, and apply the one-data result.  Iterate
with the remaining data blocks.  This is permitted because their
tensor product with $R$ is again a subspace of a tensor power of
$S$.  The resulting summands have disjoint input tensor factors
and therefore commute and have zero intersections.
\end{proof}

\subsection{From the Lie algebra to the complete product map}

Every vector in $S^{\otimes m}$ has maximally mixed one-party
marginals.  If one $K_i$ is singular, a nonzero vector $K\psi$
would have a rank-deficient marginal at position $i$, which is
impossible.  Hence a nonzero branch has all $K_i$ invertible.
Write its polar decomposition as
\[
 K=cUe^H,
 \qquad U=\bigotimes_iU_i,
 \qquad H=\sum_iH_i^{(i)},
 \qquad H_i=H_i^*,\quad\operatorname{Tr}H_i=0,
\]
absorbing the positive determinant factors into $c\ne0$.
For the normalized projector $\rho_D$ define
$f(x)=\log\operatorname{Tr}(\rho_De^{2xH})$.
The full local marginals at $x=0$ and, after applying $U^*$, at
$x=1$ give $f'(0)=f'(1)=0$.
The second derivative is four times the variance of $H$ in the
normalized tilted state, and is nonnegative.  Thus $f'$ vanishes
on $[0,1]$, its variance at zero is zero, and $H$ annihilates $D$.
Consequently $K|_D=cU|_D$.

Since $UD\subseteq S^{\otimes m}$, conjugation by $U^*$ sends
the collective output algebra
$\mathfrak g^{\oplus m}$ into $\mathfrak h_D$.
For output block $b$, let
\[
 \phi_b:\mathfrak g\longrightarrow
     \left(\bigoplus_{a=1}^t\mathfrak g_a\right)\oplus\mathfrak h_R
\]
be this homomorphism.  Its projection to any $\mathfrak g_a$ is
either zero or an automorphism, since $\mathfrak g$ is simple.
For each fixed $a$, at most one output block has a nonzero
projection: images of distinct output factors commute, whereas
$\mathfrak g_a$ has zero center.
There must be such an output block.  Otherwise the local
conjugates of all output generators would act trivially on input
data factor $a$.  The associative algebra generated by the
output $\mathfrak g^{\oplus m}$ at each physical position is
$\operatorname{End}(V^{\otimes m})$, which cannot act trivially
on that factor.  Denote this unique output by $\iota(a)$.

To see that $\iota$ is injective and that no resource generator
is mixed into its image, fix an output $b$ with a nonzero data
projection.  At a physical position its representation has the
form
\[
 X\longmapsto
       \sum_{a:\,\iota(a)=b}\alpha_a(X)^{(a)}
          +\beta_i(X),
\]
where each $\alpha_a$ is an automorphism of $\mathfrak{su}(n)$
and $\beta_i$ acts on the resource factor.
This representation is unitarily equivalent to
$n^{m-1}$ copies of the fundamental representation.
Complexify and decompose the resource representation into
irreducibles.  A summand of highest weight $\mu$ then has in
its tensor product the highest weight
\[
 \mu+\sum_{a:\,\iota(a)=b}\lambda_a,
 \qquad \lambda_a\in\{\omega_1,\omega_{n-1}\},
\]
where the two choices coincide for $n=2$.
All coefficients in the basis of fundamental weights are
nonnegative.  The displayed weight can equal $\omega_1$ only
when exactly one data factor occurs, its weight is $\omega_1$,
and $\mu=0$.  Therefore $\iota$ is injective,
$\beta_i=0$, and the relevant data automorphism is inner.

For every data factor choose a unitary $v_a\in\mathrm{SU}(n)$
with $\alpha_a(X)=v_a^*Xv_a$.  The automorphism is the same at
all physical positions because the summand $\mathfrak g_a$ is
collective.  The commutant of the full matrix algebras of the data
factors now gives
\[
 U_i=\Pi_\iota\left(v_1\otimes\cdots\otimes v_t\otimes W_i\right),
\]
up to phases absorbed in $W_i$ or the scalar.
Each $v_a^{\otimes r}$ fixes $C_a$, and therefore the restriction
of $U$ has the asserted form.  The output support implies
$WR\subseteq S^{\otimes s}$.
Conversely the stated physical permutations and resource
unitaries implement every such map.

For a separable completely positive map, positivity of its Kraus
sum on one faithful input forces every product Kraus operator
individually to return $D$ to the output sector.  Applying the
product-operator result gives the asserted sum.  Each nonzero
branch has squared norm $|c|^2$ on every unit vector in $D$.
This proves the constant trace multiplier and, by tensoring the
operator identities with an identity operator, all reference-system
statements.  This completes the proof of
Theorem~\ref{thm:arbitrary-singlet-resource-routing}.

\subsection{Channels, exact catalysts and approximate return}

Take one data code $C$ with $\dim C\ge2$, an arbitrary resource
state $\tau$ supported on $S^{\otimes s}$, and a nonzero accepted
separable operation with the final support condition above.
Its success probability $p$ is independent of the data state.
Condition on acceptance and keep any designated output block.
Theorem~\ref{thm:arbitrary-singlet-resource-routing} gives
\begin{equation}
 \mathcal N(X)=aX+\operatorname{Tr}(X)\sigma,
 \qquad 0\le a\le1,\quad \sigma\succeq0,\quad
 \operatorname{Tr}\sigma=1-a.
 \label{eq:identity-replacement-channel}
\end{equation}
Here $X$ is embedded from $\operatorname{End}(C)$ into
$\operatorname{End}(S)$.  The first term consists of branches
routing data to the designated output; all other branches give
a replacement state independent of the input.  With a reference
$Q$, the exact formula is
\[
 (\mathcal N\otimes I_Q)(\omega_{CQ})
       =a\omega_{CQ}+\sigma\otimes\omega_Q.
\]
This is the complete union of possible one-output channels when
the resource state may be chosen: initialize one extra block in
$\sigma/(1-a)$ and randomly choose between the identity and a
whole-block swap.  For a fixed prescribed resource, the theorem
asserts the necessary form, and the reachable replacement states
retain the resource-conversion constraint in the main theorem.

In particular, the only unitary logical channel is the identity.
For any target unitary $V_C$ on the $d$-dimensional code $C$,
the conditional entanglement fidelity satisfies
\[
 F_{\mathrm e}(\mathcal N,V_C)
 \le \frac{a|\operatorname{Tr}V_C|^2+1-a}{d^2}
 \le\frac{\max\{|\operatorname{Tr}V_C|^2,1\}}{d^2}.
\]
If the replacement state is supported on $C$, the first inequality
is equality.  In particular every traceless target unitary has
entanglement fidelity at most $1/d^2$.

Suppose instead that each resource output block is required to
have its original marginal for every data state.  If $a_j$ is the
probability of routing data to output $j$, that block has marginal
\[
 a_j\rho+(1-a_j)\eta_j
\]
for some fixed state $\eta_j$ (with the constant term interpreted
without normalization when $a_j=1$).  Comparing two distinct data
states shows $a_j=0$ for every resource output.  All probability
therefore routes data to its original output, and the conditional
channel on data and any reference is the identity.
The initial resource may be entangled and mixed; only its individual
output marginals are required to return.  No condition on the
correlations between the returned resource blocks is needed.

There is also a quantitative consequence with the same exact
singlet-sector return.  Write
$D(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1$.
If each resource marginal returns within trace distance
$\varepsilon_j$ of its original value, uniformly over all data
states, choose orthogonal data states $\rho_0,\rho_1$.
Their $j$th output marginals have distance exactly $a_j$, while
the triangle inequality bounds this by $2\varepsilon_j$.
Consequently
\[
 \frac12\|\mathcal N-\operatorname{id}_C\|_\diamond
       \le 1-a_0
       \le \min\left\{1,\;2\sum_{j=1}^s\varepsilon_j\right\}.
\]
The factor two for an individual marginal is sharp for a logical
qubit: swap the data with a maximally mixed logical qubit resource.
The resource marginal then returns within distance $1/2$ uniformly,
and the data has been replaced completely.
The estimate permits arbitrarily many resource blocks and makes
the accumulated marginal-error dependence explicit.  Approximate
return to the singlet sector itself is a separate problem.

\begin{corollary}[Uniform error barrier for a traceless logical unitary]\label{entry20}\label{orig134-20}
\label{cor:traceless-unitary-error-barrier}
Let $\dim C=d\ge2$, and let $V_C$ be a traceless unitary on $C$.
Among all accepted protocols in Theorem~\ref{thm:arbitrary-singlet-resource-routing}
with one unknown data block, arbitrary finite entangled singlet
resources, and one retained output, the optimal normalized
error is exactly
\[
 \inf_{\mathcal N}\frac12
       \|\mathcal N-\operatorname{Ad}_{V_C}\|_\diamond
       =1-\frac1{d^2}.
\]
The infimum is attained using one maximally mixed logical
resource block and a whole-block swap.
\end{corollary}
\begin{proof}
Apply a candidate channel and the target unitary to one half of
a maximally entangled $d$-dimensional state.  The preceding
entanglement-fidelity bound is $F\le1/d^2$.
The two-outcome test onto the target pure state gives trace
distance at least $1-F$, so the diamond error is at least
$1-1/d^2$.
For the upper bound use the replacement channel
$\mathcal D(X)=\operatorname{Tr}(X)I_C/d$.
Unitary invariance reduces the comparison to $\operatorname{id}_C-\mathcal D$.
For a pure input with Schmidt probabilities $p_1,\ldots,p_d$
(allowing zero probabilities), the Hermitian difference
\[
 |\psi\rangle\langle\psi|-I_C/d\otimes\rho_Q
\]
has at most one positive eigenvalue $\lambda$.
Its positive eigenvalue satisfies
\[
 \sum_{i=1}^d\frac{p_i}{\lambda+p_i/d}=1.
\]
For fixed $\lambda>0$, the function
$p\mapsto p/(\lambda+p/d)$ is concave.
At $\lambda_*=1-1/d^2$, Jensen's inequality makes the left side
at most $1$, so $\lambda\le\lambda_*$.
The trace distance is precisely this positive eigenvalue because
the difference has trace zero.  Convexity handles mixed inputs,
and a reference of dimension $d$ suffices for the diamond norm.
Equality holds for all $p_i=1/d$.
The whole-block swap with resource $I_C/d$ implements $\mathcal D$.
\end{proof}

\begin{researchquestion}\label{entry21}\label{orig134-21}
For each of the triality actions, what is the smallest local dimension and block length allowing exact implementation under correction of a prescribed number of erasures?
\end{researchquestion}

\section{All operations on arbitrarily many singlet-code blocks}
\label{sec:multicopy-singlet}

Let $n\ge2$ and $0\ne C\subseteq\mathcal S_{n,r}$, where
$\mathcal S_{n,r}\subseteq(\mathbb C^n)^{\otimes r}$ is the collective
$\mathrm{SU}(n)$ singlet space.  For $m\ge1$ encoded blocks, regroup
$C^{\otimes m}$ into $r$ parties, so that party $i$ holds the $m$
physical systems at position $i$.  A transversal product operator has
the form $K=\bigotimes_{i=1}^rK_i$ with
$K_i\in\operatorname{End}((\mathbb C^n)^{\otimes m})$.
Thus the local factors may couple all $m$ encoded blocks arbitrarily.

The physical stabilizer partition $\mathcal A$ of $C$ is determined
by its two-site covariance: with $P$ the code projector and
$\rho=P/\dim C$, write
\[
 \operatorname{Tr}(\rho X^{(i)}Y^{(j)})
       =R_{ij}\operatorname{Tr}(XY)
 \quad(\operatorname{Tr}X=\operatorname{Tr}Y=0).
\]
Lemma~\ref{lem:one-copy-covariance} says that $R$ is positive
semidefinite, $R_{ii}=1/n$, and its kernel consists exactly of
the vectors constant on the parts of $\mathcal A$.  Moreover
\[
 C\subseteq\bigotimes_{A\in\mathcal A}\mathcal S_{n,|A|},
 \qquad n\mid |A|,
\]
and the off-diagonal covariance between different parts vanishes.
A part of size two is necessarily a qubit singlet pair and factors
from $C$ as a fixed one-dimensional state.

There is a unique finest partition $\mathcal B$ of $\mathcal A$
for which the code factors as
\[
 C=\bigotimes_{B\in\mathcal B}C_B,
 \qquad
 C_B\subseteq\bigotimes_{A\in B}\mathcal S_{n,|A|}.
\]
Here and below one-dimensional fixed factors may be omitted from
the logical tensor product.  For
$\boldsymbol\pi=(\pi_B)_{B\in\mathcal B}\in
\prod_{B\in\mathcal B}S_m$, let $W_{\boldsymbol\pi}$ permute the
$m$ copies of $C_B$ by $\pi_B$, independently for different $B$.

\begin{theorem}[Complete classification for every number of blocks]\label{entry22}\label{orig134-22}
\label{thm:multicopy-singlet-operations}
For every $m\ge1$, the following statements hold.
\begin{enumerate}
\item Every product operator $K$ satisfying
      $KC^{\otimes m}\subseteq C^{\otimes m}$ either annihilates
      the whole code or restricts to
      \[
        K|_{C^{\otimes m}}=cW_{\boldsymbol\pi}
        \quad(c\ne0).
      \]
\item A separable completely positive map $\Phi$ whose output on
      $\rho^{\otimes m}$ is supported on $C^{\otimes m}$ restricts
      on the entire operator algebra of that code to
      \[
        \Phi(X)=\sum_{\boldsymbol\pi}
              p_{\boldsymbol\pi}
              W_{\boldsymbol\pi}XW_{\boldsymbol\pi}^{*},
        \qquad p_{\boldsymbol\pi}\ge0.
      \]
      Conversely every such nonnegative combination has a separable
      implementation.  The restricted map is trace nonincreasing precisely when
      $\sum_{\boldsymbol\pi}p_{\boldsymbol\pi}\le1$.
\item Every accepted outcome of such a separable instrument has
      a probability independent of the logical input, including
      inputs entangled with an arbitrary reference system.
\end{enumerate}
If $C$ is indecomposable with respect to its physical stabilizer
parts, the only product logical operations, for every $m$, are
scalar multiples of permutations of the $m$ whole encoded blocks.
In particular, adding arbitrarily many encoded blocks does not
produce an entangling transversal logical gate.
\end{theorem}

\begin{corollary}[The exact logical group and the classical record]\label{entry23}\label{orig134-23}
\label{cor:multicopy-group-record}
Let $q$ be the number of factors $C_B$ of dimension at least two.
The projective group of transversal logical unitaries on
$C^{\otimes m}$ is exactly $(S_m)^q$, acting by permutations of
copies of those factors.  The complete cone of code-preserving
separable completely positive maps is the nonnegative span of
their unitary conjugations.

For every code-preserving separable instrument, the classical
record is independent of the logical input.  More precisely, if
the input is any state $\omega$ of the code and a reference $R$,
and outcome $y$ is accepted, then the joint marginal of its
record and the reference is
\[
 |y\rangle\langle y|\otimes p_y\omega_R.
\]
Here $p_y$ depends only on the instrument.  The statement applies
to every refinement of the record by outcomes of local measurements
in a successful finite-round LOCC protocol.
\end{corollary}

\begin{corollary}[Every full singlet sector and every singlet logical qubit]\label{entry24}\label{orig134-24}
\label{cor:full-singlet-multicopy}
For $C=\mathcal S_{n,r}$ with $r>2$ and $n\mid r$, the only
transversal logical product operations on $C^{\otimes m}$ are
scalar multiples of permutations of whole encoded blocks.
The same conclusion holds for every two-dimensional singlet
code, in every local dimension and every rank in which it exists.
\end{corollary}
\begin{proof}
For the full singlet sector, permutation symmetry makes all
off-diagonal covariance entries equal.  Since $R\mathbf1=0$
and $R_{ii}=1/n$, they equal $-1/[n(r-1)]$.  The covariance
graph is connected, so there is only one physical stabilizer
part.  A two-dimensional code has only one tensor factor of
dimension greater than one, because its factor dimensions multiply
to two.  Fixed one-dimensional factors do not affect its logical
permutation group.
\end{proof}

The hypothesis concerns the final accepted map.  All finite-round
LOCC protocols between the $r$ parties are included when their final
accepted output satisfies that support condition.  Intermediate
states need not remain in the code.  Operations coupling distinct
physical positions within one encoded block are outside this
transversal partition.

\begin{lemma}[Hadamard powers of a simplex Gram matrix]\label{entry25}\label{orig134-25}
\label{lem:simplex-hadamard}
Let $R$ be positive semidefinite of size $s\ge3$, with
$\ker R=\mathbb C\mathbf1$.  Then its entrywise power
$R^{\circ t}$ is positive definite for every integer $t\ge2$.
\end{lemma}
\begin{proof}
Realize $R$ as the Gram matrix of vectors $v_1,\ldots,v_s$.
Its kernel hypothesis says that $v_1,\ldots,v_{s-1}$ are a basis
of their span and $v_s=-\sum_{i<s}v_i$.
If $\sum_i a_iv_i\otimes v_i=0$, express the left side in that
basis.  Every off-diagonal coefficient is $a_s$, so $a_s=0$
because $s-1\ge2$; then the diagonal coefficients give $a_i=0$.
Thus the squares are linearly independent.  Choose a linear
functional $\ell$ nonzero on each $v_i$.  Contracting $t-2$ factors
in a relation between $v_i^{\otimes t}$ gives a relation between
$\ell(v_i)^{t-2}v_i^{\otimes2}$, which is again trivial.
The Gram matrix of these independent tensors is $R^{\circ t}$.
\end{proof}

\begin{lemma}[Identity component on all encoded blocks]\label{entry26}\label{orig134-26}
\label{lem:multicopy-stabilizer-algebra}
Remove the fixed qubit singlet pairs.  Modulo local scalar
operators, the Lie algebra of transversal unitaries preserving
$C^{\otimes m}$ is exactly
\[
 \bigoplus_{A\in\mathcal A}\bigoplus_{a=1}^{m}
                       \mathfrak{su}(n)_{A,a},
\]
where $\mathfrak{su}(n)_{A,a}$ acts collectively on the sites in
$A$ of copy $a$.  Each summand annihilates $C^{\otimes m}$.
\end{lemma}
\begin{proof}
First, for every local operator $X$ at a single physical position,
\[
 P X^{(i)}P=(\operatorname{Tr}X/n)P.
\]
Tensoring this identity shows that every operator at one regrouped
party compresses to its normalized trace on $C^{\otimes m}$.
Consequently a sum $H=\sum_iH_i^{(i)}$ of traceless Hermitian
local generators preserves the code if and only if it annihilates
the code.  Indeed its compression is zero, while preservation
makes the compression equal its restriction.

Choose a traceless Hilbert--Schmidt orthonormal Hermitian basis
$T_1,\ldots,T_{n^2-1}$ of $\operatorname{End}(\mathbb C^n)$,
and use tensor products with identities as an orthogonal basis
of each local $m$-system operator space.  Index a basis tensor
by its nonempty support $S\subseteq\{1,\ldots,m\}$ and by the
basis labels on $S$.  Correlations for distinct supports vanish,
because a factor in their symmetric difference has zero one-copy
expectation.  For equal supports, collective invariance makes
distinct basis labels orthogonal.  The covariance matrix for
the coefficients at different physical sites is therefore
$R^{\circ |S|}$.

For $|S|=1$, its kernel consists exactly of constants on the
parts $A$.  For $|S|\ge2$, the covariance matrix is block diagonal
with the corresponding Hadamard powers of $R|_A$.  Every remaining
part has size at least three, so
Lemma~\ref{lem:simplex-hadamard} makes all these blocks positive
definite.  Hence only the single-copy collective generators can
annihilate the code.  They do annihilate it by the singlet condition,
which proves the assertion in both directions.
\end{proof}

\begin{lemma}[The full unitary stabilizer]\label{entry27}\label{orig134-27}
\label{lem:multicopy-full-stabilizer}
Every transversal unitary preserving $C^{\otimes m}$ acts on it,
up to a scalar, by independently permuting copies of each
physical stabilizer part $A$.  Such a permutation preserves
$C^{\otimes m}$ exactly when it is constant on each part $B$
of the finest code tensor factorization.
\end{lemma}
\begin{proof}
First omit fixed singlet pairs.  A unitary in the full stabilizer
normalizes the Lie algebra in
Lemma~\ref{lem:multicopy-stabilizer-algebra}, and hence permutes
its simple ideals.  A product of local unitaries preserves the
set of physical sites on which an ideal acts nontrivially.
It can therefore only permute the $m$ ideals with the same
site support $A$.  Write this permutation as $\pi_A$.
It is the same at every site in $A$, since it is a permutation
of the global simple ideals.

After removing the local copy permutations, the unitary at site
$i\in A$ preserves each of the $m$ commuting full matrix algebras
$\operatorname{End}(\mathbb C^n)$ acting on the individual
copies.  Every automorphism of a complex full matrix algebra is
inner, so this local unitary is a scalar times a tensor product
of $m$ unitaries.  One way to see the last assertion is to remove
an implementing unitary on each factor in turn; the remaining
operator commutes with all factors and is therefore scalar.
The implementing projective unitary is common to all sites of
$A$, because the normalized global simple ideal has one shared
Lie-algebra coordinate at those sites.  Thus all these factors
are collective rotations on the corresponding singlet parts
and act as scalars.  This also excludes an outer-automorphism
loophole: conjugation acts complex linearly on the actual full
matrix algebra and preserves its multiplication, rather than
implementing its opposite multiplication.

For a removed qubit singlet pair, its $m$ copies form a maximally
entangled state across its two regrouped parties.  Preservation
permits any unitary at one end with the uniquely corresponding
conjugate unitary at the other.  These operations act as a scalar
on that fixed state and have no action on the remaining code.
Conversely, a product unitary cannot couple either of these
parties to a different physical site.  The omission is harmless.

It remains to identify which independent copy permutations
preserve the code.  Work with the density matrix $\rho=P/\dim C$
on the tensor factors indexed by $A\in\mathcal A$.  Suppose a
collection $(\pi_A)$ preserves $\rho^{\otimes m}$.  For an output
copy $j$, group the factors $A$ according to their source copy
$a=\pi_A^{-1}(j)$.  Independence of the input copies gives the
output marginal
\[
 \rho=\bigotimes_{a=1}^{m}\rho_{I_{a,j}},
 \qquad I_{a,j}=\{A:\pi_A^{-1}(j)=a\}.
\]
Tensor-factorization partitions of a density matrix are closed
under common refinement: if $\rho$ factors over partitions
$\mathcal P,\mathcal Q$, then each $\mathcal P$ marginal factors
over its intersections with $\mathcal Q$, which gives the common
refinement.  Thus a unique finest factorization exists, and every
$B$ in it lies within every $I_{a,j}$.  The permutations $\pi_A$
are consequently equal for all $A\in B$.

Finally, every density factor of a normalized projector is a
normalized projector.  Fixing nonzero eigenvalues of all its
other factors shows that any two nonzero eigenvalues of that
factor must agree.  The finest density factorization therefore
is exactly the asserted code factorization $C=\bigotimes_B C_B$.
Conversely, permuting copies independently within those code
factors visibly preserves $C^{\otimes m}$ and is implemented by
the corresponding local copy permutations at every site.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multicopy-singlet-operations}]
Put $\widetilde C=C^{\otimes m}$ and
$\widetilde\rho=\rho^{\otimes m}$.  Every nonzero vector in
$\widetilde C$ has marginal $I/n^m$ at every regrouped party,
by the single-party compression identity in the proof above.
If $K\widetilde C\subseteq\widetilde C$ and any local factor
$K_i$ is singular, every output vector has a rank-deficient
marginal at that party.  Hence every output vector is zero.
Otherwise $K$ is invertible and maps $\widetilde C$ onto itself.

Write its positive polar decomposition as
\[
 K=cUe^T,\qquad T=\sum_i H_i^{(i)},\qquad
 H_i=H_i^*,\quad\operatorname{Tr}H_i=0,
\]
with $U$ a product unitary.  For
$f(t)=\log\operatorname{Tr}(\widetilde\rho e^{2tT})$, both
endpoint normalized states have marginals $I/n^m$.  At $t=0$
this is the input, and at $t=1$ it is the output conjugated by
the local unitary $U^*$.  Thus $f'(0)=f'(1)=0$.
The identity $f''(t)=4\operatorname{Var}_{\rho_t}(T)\ge0$
forces $T\widetilde C=0$.  Therefore $K|_{\widetilde C}=cU|_{\widetilde C}$,
and $U$ preserves $\widetilde C$.  The full unitary classification
now proves the first assertion.

For a separable map, write its Kraus operators as products $K_\alpha$.
The output support hypothesis and positivity give
\[
 0=\sum_\alpha
   \|(I-P_{\widetilde C})K_\alpha\widetilde\rho^{1/2}\|_{\mathrm{HS}}^2.
\]
Since $\widetilde\rho$ is faithful on the code, each Kraus
operator maps it into itself.  The first assertion makes every
nonzero restriction $c_\alpha W_{\boldsymbol\pi_\alpha}$.
Collecting squared moduli gives the stated cone of maps.
The converse follows from the physical copy-permutation
implementations.  Their restrictions are unitary, so the trace
of the output is $(\sum p_{\boldsymbol\pi})\operatorname{Tr}X$.
The same calculation holds after tensoring with any reference
identity, and outcome-by-outcome for a separable instrument.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:multicopy-group-record}]
Every permutation in the displayed product is implemented by
local copy permutations at the appropriate physical sites.
On a vector space of dimension at least two the permutation
representation on its $m$th tensor power is faithful: an element
moving position $a$ moves a tensor with one basis vector in
position $a$ and a different basis vector everywhere else.
No nonidentity permutation acts as a scalar, because it fixes
every constant tensor.  Independence of the tensor factors now
gives the exact projective product group.  The completely positive
cone is the theorem's second assertion.
The restricted effect of each outcome is $p_y I$, so taking the
partial trace over its output gives $p_y\omega_R$.  Positivity
implies that every finer successful local branch has the same
code-support property, and the same argument applies to it.
\end{proof}

\begin{corollary}[No entanglement activation by adding encoded blocks]\label{entry28}\label{orig134-28}
\label{cor:no-multicopy-entanglement}
Suppose $\dim C\ge2$ and $C$ has a single nontrivial factor in
the preceding finest factorization.  Every successful separable
operation returning any number of copies to their code sends a
product of logical block states to a convex mixture of their
permutations.  It cannot create entanglement between the blocks,
perform an informative logical measurement, or implement any
logical unitary outside the phase-permutation group.

If an intended logical gate takes a product input to a maximally
entangled state of Schmidt rank $d$ across two groups of encoded
blocks, every such conditional output has fidelity at most $1/d$
with that target.  Its trace distance from the target is at least
$1-1/d$, independently of the number of additional product-input
encoded blocks.
\end{corollary}
\begin{proof}
The classification gives the convex mixture directly.  Product
states have squared overlap at most $1/d$ with a maximally
entangled vector, by Cauchy--Schwarz in its Schmidt decomposition;
convexity extends the bound to separable states.  Measuring the
target rank-one projector gives the stated lower bound on trace
distance.  Here fidelity with a pure target means its expectation
value in the output, and trace distance is one half the trace norm.
\end{proof}
\section{Return to the full singlet sector with different input codes}
\label{sec:heterogeneous-return}

The complete operation formula extends to different input codes
and allows the output to occupy the entire singlet sector.  For
$1\le a\le m$ let $0\ne C_a\subseteq\mathcal S_{n,r}$ have
physical stabilizer partition $\mathcal A_a$.  Put
$D=C_1\otimes\cdots\otimes C_m$ and regroup the physical systems
by their $r$ positions as before.  Assume that every part of every
$\mathcal A_a$ has size at least three.  This assumption holds
automatically for $n\ge3$.  For qubits it excludes precisely
fixed singlet-pair factors.

For each position $i$, let $\pi_i\in S_m$ send an input copy
label to an output copy label, and let $\Pi_{\boldsymbol\pi}$
be the corresponding physical permutation.  The admissibility
condition is
\begin{equation}
 \pi_i(a)=\pi_j(a)
 \quad\text{whenever }i,j\in A\in\mathcal A_a.
 \label{eq:copy-routing-condition}
\end{equation}
It says exactly that all physical systems of each input stabilizer
part are sent together to one output copy.  Since $\pi_i$ is a
permutation, every output copy has exactly one system at every
physical position.

\begin{theorem}[All product operations returning to the full sector]\label{entry29}\label{orig134-29}
\label{thm:heterogeneous-singlet-return}
Under these hypotheses, a product operator $K=\bigotimes_i K_i$
satisfying
\[
 KD\subseteq\mathcal S_{n,r}^{\otimes m}
\]
either annihilates $D$ or restricts to
$c\Pi_{\boldsymbol\pi}|_D$ for $c\ne0$ and a collection of
permutations satisfying \eqref{eq:copy-routing-condition}.
Conversely every such physical permutation takes $D$ into the
full output sector.

More generally, a separable completely positive map returning
one state with support exactly $D$ to the full output sector
restricts on $\operatorname{End}(D)$ to
\[
 \Phi(X)=\sum_{\boldsymbol\pi}p_{\boldsymbol\pi}
          \Pi_{\boldsymbol\pi}X\Pi_{\boldsymbol\pi}^{*},
 \qquad p_{\boldsymbol\pi}\ge0,
\]
where the sum is over the admissible permutations.  Every such
sum is realizable, and its trace multiplier is
$\sum p_{\boldsymbol\pi}$.  For an accepted trace-nonincreasing
map this sum is at most one and is its success probability on
every logical input, including inputs entangled with a reference.

If every input covariance graph is connected, only permutations
of entire encoded copies occur, even though the input codes may
differ and the output is allowed throughout the full singlet sector.
\end{theorem}

\begin{lemma}[Mixed covariance products]\label{entry30}\label{orig134-30}
\label{lem:mixed-covariance-products}
Let $R$ and $S$ be positive semidefinite matrices on the same
finite index set.  Suppose that each is block diagonal over
some partition, that each diagonal block has kernel precisely
the constants, and that every block in both partitions has size
at least three.  Then $R\circ S$ is positive definite.  Its
entrywise product with any further positive semidefinite matrix
with positive diagonal remains positive definite.
\end{lemma}
\begin{proof}
Write $R_{ij}=\langle v_i,v_j\rangle$ and
$S_{ij}=\langle w_i,w_j\rangle$, choosing mutually orthogonal
spans for distinct blocks of each partition.  The vectors within
one block have precisely the dependence that their sum is zero.
In particular they are nonzero, and any two distinct $w_i,w_j$
are linearly independent: in different blocks they are orthogonal;
in a common block a two-term relation would contradict its unique
dependence, whose support has at least three elements.

Suppose $\sum_i c_i v_i\otimes w_i=0$.  Projecting the first
factor onto the span of an $R$ block $A$ gives the same relation
restricted to $A$.  Fix $i_0\in A$.  The vectors $v_i$ for
$i\in A\setminus\{i_0\}$ are independent and
$v_{i_0}=-\sum_{i\ne i_0}v_i$.  Therefore
\[
 c_iw_i=c_{i_0}w_{i_0}\qquad(i\in A\setminus\{i_0\}).
\]
If $c_{i_0}=0$, all coefficients on $A$ vanish.  If it is
nonzero, every $w_i$ on $A$ is proportional to $w_{i_0}$,
contradicting the preceding pairwise independence.  Thus all
coefficients vanish on every block.  The Gram matrix of the
independent tensors $v_i\otimes w_i$ is $R\circ S$.

For the last assertion, if $H\succeq\lambda I$ with $\lambda>0$
and $T\succeq0$ has positive diagonal, the Schur product theorem
gives $H\circ T\succeq\lambda\operatorname{diag}(T)\succ0$.
The Schur product theorem itself follows by taking Gram tensors,
so no further positivity hypothesis is involved.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:heterogeneous-singlet-return}]
Use the product of the maximally mixed code states on $D$.
As in Lemma~\ref{lem:multicopy-stabilizer-algebra}, the local
operator basis separates by the subset of input copies on which
it is traceless.  For a support $T\subseteq\{1,\ldots,m\}$ its
covariance is the entrywise product of the one-copy matrices
$R_a$ for $a\in T$.  Lemma~\ref{lem:mixed-covariance-products}
makes it positive definite whenever $|T|\ge2$.
Thus the complete pointwise stabilizer Lie algebra, with each
local generator traceless, is
\[
 \mathfrak h_D=
 \bigoplus_{a=1}^{m}\bigoplus_{A\in\mathcal A_a}
                         \mathfrak{su}(n)_{a,A}.
\]
In particular its projection at any one physical position is
exactly the direct sum of the $m$ single-copy algebras
$\mathfrak{su}(n)^{\oplus m}$.

Every vector in either $D$ or $\mathcal S_{n,r}^{\otimes m}$
has maximally mixed one-party marginals.  Therefore a product
operator with a singular local factor must annihilate $D$.
For an invertible product operator, apply the same convexity
argument as in Theorem~\ref{thm:multicopy-singlet-operations}
to $K=cUe^T$.  The endpoint marginals make $T$ annihilate $D$,
so $K|_D=cU|_D$ and $UD\subseteq\mathcal S_{n,r}^{\otimes m}$.
Surjectivity onto the full output sector is not used.

The output sector is annihilated by the global collective
algebra $\mathfrak g^{\oplus m}$, with
$\mathfrak g=\mathfrak{su}(n)$ and one summand for each output
copy.  Consequently
\[
 U^*\mathfrak g^{\oplus m}U\subseteq\mathfrak h_D.
\]
At each physical position $i$, this gives an inclusion of
$U_i^*\mathfrak g^{\oplus m}U_i$ into the local input algebra
$\mathfrak g^{\oplus m}$.  Both have dimension
$m(n^2-1)$, so the inclusion is equality.  The normalizer argument
from Lemma~\ref{lem:multicopy-full-stabilizer} now gives a local
copy permutation $\pi_i$ and one local unitary for each input
copy at that position.

Fix an input part $A\in\mathcal A_a$.  Membership of the
conjugated output generators in $\mathfrak h_D$ requires their
input-copy-$a$ component to agree at all positions of $A$.
Its component is either zero or a conjugate of an arbitrary
$X\in\mathfrak g$.  Hence the output copy label $\pi_i(a)$
is constant for $i\in A$, proving
\eqref{eq:copy-routing-condition}.  Their nonzero components
also agree, so the local unitaries on this input part are
projectively equal.  They act as one collective rotation on
that part, which fixes $D$.  It follows that
$U|_D$ is a scalar times $\Pi_{\boldsymbol\pi}|_D$.

Conversely, an admissible permutation places complete input
singlet parts into each output copy.  Independent collective
invariance of those parts proves that the whole output belongs
to $\mathcal S_{n,r}^{\otimes m}$, including when the logical
input is entangled between the input codes or their parts.
Finally, positivity of the Kraus sum and faithfulness on $D$
reduce a separable map to the product-operator assertion on each
Kraus branch.  Summing squared moduli proves the complete formula
and its reference-system extension.
\end{proof}

\begin{corollary}[Exact singlet resources cannot catalyze a logical operation]\label{entry31}\label{orig134-31}
\label{cor:singlet-catalysis}
Let $\dim C_1\ge2$ and suppose its physical covariance graph is
connected.  Initialize any finite collection of additional encoded
blocks in a product state $\tau_2\otimes\cdots\otimes\tau_m$,
where each $\tau_a$ is supported in $\mathcal S_{n,r}$ and its
support has no fixed singlet-pair factor.  Assume likewise that
the preceding no-pair hypothesis holds for $C_1$; these conditions
are automatic for $n\ge3$.

Consider an accepted separable operation that returns the whole
output to $\mathcal S_{n,r}^{\otimes m}$ for every input state
on $C_1$.  If each additional block's marginal is returned exactly
to $\tau_a$ after conditioning on success, for every logical input,
then the operation on the first block is the identity and its
success probability is independent of that input.  The statement
allows correlations between the returned resource blocks.
It also holds for inputs entangled with an arbitrary reference.
\end{corollary}
\begin{proof}
Apply the theorem to $C_a=\operatorname{supp}\tau_a$ and to a
faithful input on $C_1$.  Every nonzero product branch is a scalar
times an admissible permutation.  Since the first covariance
graph is connected, that branch sends the entire unknown input
to one output block $j$.  Its other output blocks are independent
of the unknown input; they may be correlated with one another.

Let $w_j\ge0$ be the total squared Kraus weight of branches that
send the input to output block $j$.  The success probability
$p=\sum_jw_j$ is independent of the input.  For $j\ge2$, its
unnormalized marginal consequently has the form
\[
 w_j\sigma+F_j,
\]
where $\sigma$ is the input density matrix and $F_j$ is independent
of it.  Exact return requires this to equal $p\tau_j$ for every
$\sigma$ on $C_1$.  Choosing two distinct such states gives
$w_j=0$.  Positivity then eliminates every branch that sends the
input to a resource position.  All remaining branches send it
unchanged to the first output position.  The first marginal is
therefore $p\sigma$, and the same operator identity preserves its
joint state with any reference after conditioning on success.
\end{proof}

\begin{researchquestion}\label{entry32}\label{orig134-32}
Can a resource returned only through its individual block marginals enlarge the reversible logical group if arbitrary correlations with the output are allowed and the logical channel is exact?
\end{researchquestion}

\section{Operations that consume encoded blocks}
\label{sec:consuming-blocks}

The classifications above retain every output block in the specified
singlet sectors.  Consuming encoded
resource states permits the familiar gate-teleportation operation
\cite{c134-GottesmanChuang}, with the following exact normalization.
Let $D=\dim C$, let $e_1,\ldots,e_D$ be an orthonormal code basis,
and let $L$ be any logical unitary.  Prepare
\[
 |\Omega_L\rangle=\frac1{\sqrt D}
                \sum_{a=1}^{D}\overline{e_a}\otimes Le_a.
\]
Complex conjugation is taken in the physical product basis.
Since complex conjugation preserves the singlet space,
this resource lies in
$\overline C\otimes C\subseteq\mathcal S_{n,r}^{\otimes2}$.
At each physical position project the input and the first resource
factor onto $n^{-1/2}\sum_{j=1}^n|j,j\rangle$.  These are local
operations on the regrouped parties.  Their joint accepted
contraction is
\[
 (\langle\Omega_{n^r}|\otimes I)
       (|\psi\rangle\otimes|\Omega_L\rangle)
        =\frac1{\sqrt{n^rD}}L|\psi\rangle.
\]
It therefore implements $L$ with probability $1/(n^rD)$,
while consuming the measured blocks.  The same construction for
an arbitrary unitary on $k$ logical blocks has probability
$(n^rD)^{-k}$.  The required resource state contains the specified
logical gate; its preparation is not supplied by the
code-preserving operation cone classified above.

For a code with several nontrivial tensor factors, independent
copy permutations can also redistribute entanglement already
present between factors of an input block.  This is why the
no-entanglement statement is made for a single nontrivial
indecomposable factor.  The exact group and cone classification
applies without that restriction.

\end{document}